\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.12in,top=1.02in,bottom=1.06in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{graphicx,booktabs,array,microtype,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing}
\definecolor{ink}{HTML}{163858}
\definecolor{sea}{HTML}{00665F}
\definecolor{ocher}{HTML}{A54B14}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=ink,bookmarksnumbered=true,pdfauthor={Mingchang Liu}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\author{Mingchang Liu}
\date{}

\title{Polynomial resource lists for nearly reversible\\ conversion of multipartite entanglement}
\hypersetup{pdftitle={Polynomial resource lists for nearly reversible conversion of multipartite entanglement}}
\begin{document}
\maketitle
\begin{abstract}
How many pure states suffice as resources for storing multipartite
entanglement with a small loss? For any fixed number of parties and
local dimensions, we construct a list of size polynomial in
\(1/\varepsilon\). From \(n\) copies of any known pure state the parties
can produce a product of listed states and recover at least
\((1-\varepsilon)n-o(n)\) copies. Both conversions use local operations
and classical communication, with vanishing error on the entire output.
The list is independent of the source. Exponents \(5\) and \(15\)
suffice for three and four qubits. The parties pay for
communication with entanglement from the input, even across cuts
of arbitrarily small entropy.
\end{abstract}

\section{Introduction}
Two laboratories need only one kind of entangled state to store the
entanglement of an arbitrary pure state. They can concentrate many copies
into Bell pairs and later dilute the pairs to recover nearly all the
copies \cite{BBPS}. For three laboratories holding one qubit each, even
a finite list cannot in general serve the same purpose with zero
asymptotic loss \cite{GWQ,DM}. Douglas and Mghirbi \cite[Sec.~12]{DM}
ask how the number of resources changes when a small loss is allowed.

The distinction between a single list and a sequence of lists matters
here. Fix a tolerance \(\varepsilon>0\) before choosing the list.
The number of copies can be as large as desired without ever adding
a new state to the list. We show that polynomially many types suffice
at every fixed finite format.

A format \(\mathbf d=(d_1,\ldots,d_k)\) fixes the input dimensions
at \(k\) labeled laboratories. A type is a pure state on the same
laboratories, of arbitrary fixed finite local dimensions. Some factors
can be trivial. A product containing a million copies of one state
uses just one type.

\begin{theorem}\label{thm:list}
Fix a format \(\mathbf d\). For \(0<\varepsilon<1/2\) there is a list \(y_1,\ldots,y_s\)
of at most \(C_{\mathbf d}\varepsilon^{-a_{\mathbf d}}\) types with
the following property. For every known pure state \(x\) of format
\(\mathbf d\) there are nonnegative integer counts \(m_i(n),l(n)\)
with \(\liminf_{n\to\infty} l(n)/n\ge1-\varepsilon\) and conversions
\begin{equation}\label{eq:round}
 x^{\otimes n}
 \ \longrightarrow\ \bigotimes_{i=1}^s y_i^{\otimes m_i(n)}
 \ \longrightarrow\ x^{\otimes l(n)}
\end{equation}
by local operations and classical communication (LOCC).
Each arrow starts with its displayed ideal input and the trace
distance of its output from the entire target tends to zero. One can take
\(a_{(2,2,2)}=5\) and \(a_{(2,2,2,2)}=15\).
\end{theorem}

The counts are fixed before the protocol starts. The operations can
depend on \(x,n,\varepsilon\), and no quantum memory connects the two
arrows. Neither arrow uses borrowed entanglement, free quantum
communication or conditioning on success. Convergence is pointwise
in \(x\). We give no uniform threshold in \(n\) as a cut entropy
tends to zero. Trace distance means half the trace norm of the
difference of density matrices, and logarithms are to base two.

\subsection{A sufficient exponent}
Delete one-dimensional input factors, write \(k\) for the remaining
number of parties and put \(D=\prod_i d_i\). For a set \(A\) of parties
let \(K_A=\prod_{i\in A}U(d_i)\) act on their tensor product. Put
\[
 m(A)=2\prod_{i\in A}d_i-1-\max_{\|\xi\|=1}\dim_{\mathbb R}K_A\xi,
 \qquad m(\mathcal P)=\sum_{A\in\mathcal P}m(A).
\]
Thus \(m(A)\) is the codimension in the unit sphere of an orbit of
largest dimension. The local unitaries include the global phase.
Start with singleton blocks and repeatedly merge two blocks.
Write \(\mathcal P_j\) for the partition \emph{after} merge \(j\).
For \(k\ge3\) we can take
\begin{equation}\label{eq:exponent}
 a_{\mathbf d}=k-1+\frac12\max_{\text{merge chains}}
                 \sum_{j=1}^{k-1}m(\mathcal P_j).
\end{equation}
For \(k\le2\) use \(a_{\mathbf d}=0\). These are upper bounds.
The intermediate partitions in \eqref{eq:exponent} record the
successive scales at which parts of the source behave like independent
states. The \(k-1\) term pays for the range of scales. Each
\(m(\mathcal P_j)/2\) comes from covering a product set at a
resolution proportional to a square root, up to logarithmic factors.

\subsection{Why a net alone does not work}
A nearby state \(y\) with \(0<|\langle x,y\rangle|<1\) becomes
nearly orthogonal to \(x\) on taking enough copies. We must therefore
implement the correction from \(x\) to the list and also its inverse.
Even a small fixed cost per copy can be too high near a product cut.
Both sides of the cut may be highly entangled internally while the
entropy between them tends to zero.

Section~\ref{sec:fund} measures the supply on each link by the least
entropy of a cut separating its endpoints. If these quantities split
into two well separated groups, Section~\ref{sec:extract} moves
the correlations of each tightly connected group to a single member,
paying only on links within the group. This reduces the number of parties.

Even with comparable link capacities, all of them can approach zero.
Near a product vector let \(p\) be the probability of a nonzero word
in a basis adapted to that vector. At very small \(p\) we separate
the locations of the nonzero words from their internal states.
Section~\ref{sec:sparse} stores the locations as shared labels while
spending only \(O_D(p)\) Bell pairs per copy, below the entropy
scale \(p\log(1/p)\). At the other scales
Section~\ref{sec:midpoint} interpolates between nearby states.
This makes the Bell-pair cost nearly quadratic in the mesh size.
Section~\ref{sec:cover} uses that gain to count the vertices required
near each product set.

\subsection{Relation to earlier work}
Bennett, Popescu, Rohrlich, Smolin and Thapliyal \cite{BPRST}
formulated the problem of reversible generating sets.
Gu, Wang and Qiu \cite[Theorem~1 and Eqs.~(S323)--(S327)]{GWQ}
consider preparation alone. They exhibit families of \(M+1\)
three-qubit targets for which preparing all the targets from \(M\)
fixed pure types by separable channels at limiting nonnegative rates
forces a positive excess of total single-party entropy for at least
one target. Their bound applies even if the lower limit of the
trace distance is only required to be below one. Our loss counts
unrecovered copies after both conversions.
Douglas and Mghirbi \cite[Theorems~A and D]{DM} distinguish signed
exchanges from conversions through an ideal product. Our arrows use
the latter convention. Applying Theorem~\ref{thm:list} with
\(\varepsilon/2\) gives loss strictly below \(\varepsilon\) with the
same polynomial exponent.

Chaturvedi \cite[Theorems~1 and 3, Appendix~B.4]{Chat} studies the
quantum communication needed for state conversion, including the cost
of correcting small errors. In \eqref{eq:round} each quantum transmission
must be paid for on a particular link. We distill that supply from the
input and put the decoder's share in the intermediate product.

\section{Paying for communication}\label{sec:fund}

For a nonempty proper set \(U\) of parties write \(S_U=S(x_U)\)
for the von Neumann entropy of the reduced state. For two laboratories
\(a,b\), put
\[
 B_{ab}=\min_{a\in U,\, b\notin U} S_U .
\]
For an edge \(e=\{a,b\}\) write \(B_e=B_{ab}\).
A qubit sent from \(a\) to \(b\) costs one Bell pair by teleportation \cite{BBCJPW}.
The assisted distillation theorem of
\cite[Theorem~3]{SVW} and \cite[Sec.~VII]{HOW} explains why a communication
cost should be compared with \(B_{ab}\), even if the two laboratories
share little entanglement after the other parties are traced out.

\begin{lemma}\label{lem:fund}
For any \(0<R<B_{ab}\), the laboratories can distill
\(\lfloor nR\rfloor\) Bell pairs between \(a\) and \(b\) by LOCC on
\(x^{\otimes n}\), with vanishing trace distance on the whole output.
\end{lemma}

\begin{proof}
We recall the argument to specify the order of the block lengths.
With no helper, measure the Schmidt type. Its class is maximally
entangled and its log size divided by \(n\) tends in probability to
\(S_a\). Partitioning its indices into blocks of the required size
leaves a remainder of negligible probability at any strict lower rate.

Suppose now that \(C\) is a helper. On \(m\) copies it will measure in
a single orthonormal basis, chosen to keep the mean entropy large on
every split \(U|V\) of the remaining laboratories separating \(a,b\).
For the analysis of just this split, project onto the two marginal
typical spaces on \(U,V\), using log-probability windows \(m^{2/3}\).
The projections commute and succeed jointly with probability \(1-o(1)\).
Write \(\rho_U^{(m)},\rho_V^{(m)}\) for the marginals of the
normalized projected state \(\xi\), and \(S_U,S_V\) for the
single-copy entropies before projection. Then
\(\|\rho_U^{(m)}\|_\infty\le 2^{-m S_U+o(m)}\), by omitting the projection
on \(V\) for an upper bound in positive order. The same holds on \(V\).
All error bounds here are uniform over the finitely many splits.

For a Haar basis of the \(M\)-dimensional helper, let \(\tau_i\) be the
unnormalized marginal on \(U\) upon outcome \(i\) on \(\xi\), with
\(p_i=\operatorname{tr}\tau_i\). The expected sum of the tensor squares
of the basis projections is \((I+\mathsf{Swap}_C)/(M+1)\). Contracting
with the swap on \(U\) and using purity across \(UC|V\) gives
\[
 \mathbb E\sum_i\operatorname{tr}\tau_i^2
    =\frac{\operatorname{tr}(\rho_U^{(m)})^2+\operatorname{tr}(\rho_V^{(m)})^2}{M+1}.
\]
By the order-two entropy bound and Jensen's inequality,
\[
 \sum_i p_i S(\tau_i/p_i)
 \ge -\sum_i p_i\log(\operatorname{tr}\tau_i^2/p_i)+\sum_i p_i\log p_i
 \ge -\log\sum_i\operatorname{tr}\tau_i^2-\log M ,
\]
omitting zero probabilities. Taking expectations gives at least
\(m\min(S_U,S_V)-o(m)\).

For every basis the measured states on projected and original inputs
differ by \(o(1)\) in trace distance. The mean entropy is the difference
of two entropies on spaces of log dimension \(O(m)\), so the same bound
holds in expectation on the original input by entropy continuity.
For each basis the mean is at most \(m\min(S_U,S_V)\) by concavity.
Summing the nonnegative deficits over all splits gives a basis with
every deficit \(o(m)\). The projections used in finding the basis
were specific to each split. The protocol performs none of them.

For this basis on the original input let \(w_i,z_i\) be the outcome
probabilities and conditional pure states. Consider
\[
 Z=\bigotimes_{w_i>0} z_i^{\otimes \max(0,\lfloor hw_i-h^{2/3}\rfloor)} .
\]
Every separating cut of \(Z\) has entropy at least
\(mh(B_{ab}-o_m(1)-o_{h\mid m}(1))\).
Choose \(m\) and then \(h\) with this bound strictly above \(mhR\).
For \(J\) copies of \(Z\), pool all \(Jh\) measurements and sort by
their public outcomes. The probability of any shortage tends to zero
as \(J\to\infty\) with \(m,h\) fixed. Pooling avoids accumulating an
error for each copy of \(Z\). Apply induction on the number of
helpers to \(Z\), with a strict margin for discarding the final
incomplete batch of \(mh\) copies.
\end{proof}

\subsection{The budget on each link}
Let \(\delta=\varepsilon/4,\ L=\max(1,\binom{k}{2})\) and
\(N=\lfloor(1-\delta)n\rfloor\). Suppose a procedure on \(N\) copies
uses at most
\begin{equation}\label{eq:budget}
 N\delta B_e/(8L)+o(N)
\end{equation}
Bell pairs on each used edge \(e\) in each direction of the conversion,
where \(B_e>0\). For each such edge spend a separate batch of
\(\lfloor\delta n/L\rfloor\) input copies at rate \(B_e/2\) in
Lemma~\ref{lem:fund}. This gives two allowances of
\(\lceil n\delta B_e/(6L)\rceil\) pairs with room to spare.
Spend the first during encoding. Include the second in the specified
product of resources for the decoder. Thus the decoder can start
afresh with that product. Rounding and sublinear costs fit for each
fixed source, even though the required block length may diverge as
\(B_e\) tends to zero. No step uses a link with \(B_e=0\).

\subsection{Levels of the cut entropies}
A cut separating \(a,b\) also separates at least one from \(c\), so
\(B_{ab}\ge\min(B_{ac},B_{bc})\).
The edges with \(B_{ab}\ge H\) therefore form disjoint cliques.
Assume for now that all \(B_{ab}>0\). Write \(H_1>\cdots>H_\ell\)
for the distinct values and \(\mathcal P_j\) for the partition at
threshold \(H_j\). Each step merges at least two classes, so
\(\ell\le k-1\). Write
\[
 r_j=H_{j+1}/H_j\quad(j<\ell),\qquad
 t_j=H_j/H_1,\qquad t=t_\ell .
\]
For a class \(A\) at level \(j<\ell\), fix \(a\in A\) and intersect
minimizers for \(B_{ab}\) containing \(a\), one for each \(b\notin A\).
Each has entropy at most \(H_{j+1}\), so it cannot separate two
members of \(A\). Their intersection is \(A\). Entropy submodularity
(strong subadditivity \cite{LR}) and nonnegativity give
\begin{equation}\label{eq:clusterentropy}
 S_A\le (k-|A|)H_{j+1}.
\end{equation}
The same intersection for a singleton yields
\(H_1\le\max_i S_i\le(k-1)H_1\), the lower bound following by testing
singleton cuts. If some \(B_{ab}=0\), apply the intersection argument
to the classes of positive edges. Each class has entropy zero, so the
pure state splits as a tensor product across these classes.

\section{Moving a cluster to one laboratory}\label{sec:extract}

A set \(A\) of laboratories can have very little entanglement with its
complement even when each member of \(A\) has large entropy. Teleporting
all the individual systems to one laboratory may then be too expensive.
We will leave a known pure state distributed across \(A\) and move the
correlations with the complement to a single member of \(A\). The cost
will depend on the entropy of \(A\) as a whole.

Write \(\mathcal H=\bigotimes_{i\in A}\mathcal H_i\), with
\(d=\dim\mathcal H\le D\), and choose an anchor \(a\in A\). A slot is
one copy of \(\mathcal H\). A subscript \(A\) denotes the original
distribution of its factors, and \([a]\) denotes the same space held
entirely at \(a\).

\begin{lemma}\label{lem:extract}
Let \(\rho\) be a known density matrix on \(\mathcal H\), let \(\phi\)
be any unit eigenvector for its largest eigenvalue, and put
\(h=S(\rho)=-\operatorname{tr}(\rho\log_2\rho)\). For every purification
\(\xi\) of \(\rho^{\otimes N}\) with reference \(R\), the conversions
\begin{equation}\label{eq:cluster-move}
    \xi_{A R}
    \quad\longleftrightarrow\quad
    \phi_A^{\otimes N}\otimes \xi_{[a] R}
\end{equation}
can each be implemented by LOCC within \(A\) with a fixed supply of at
most
\[
    C_D N h+o(N)\quad\text{Bell pairs on each edge }ai,\quad
    i\in A\setminus\{a\},\qquad C_D=8+4\lceil\log_2 D\rceil .
\]
Each direction starts with its indicated ideal input and its own supply.
The joint trace distance to the target, including \(R\), tends to zero
as \(N\to\infty\) for fixed \(\rho\). The protocols are independent of
the purification and leave \(R\) untouched. If \(h=0\) no pairs are
needed.
\end{lemma}

\begin{proof}
Write \(1-q\) for the largest eigenvalue. When \(q=0\), the distributed
slots already factor from \(R\) as \(\phi^{\otimes N}\). The anchor
can prepare or discard its local copy. If \(q\ge 1/4\), then \(h\ge
1/2\). Indeed, for \(q\le 1/2\) grouping all other eigenvalues gives
at least the binary entropy of \(1/4\), and otherwise
\(h\ge-\log_2(1-q)\ge1\). In the forward direction gather all slots,
then prepare and distribute \(N\) copies of \(\phi\). In reverse discard
the distributed copies and send out the hosted slots. Teleportation
costs at most \(2N\lceil\log_2 D\rceil\) pairs per edge in either
direction. This covers all ties for the largest eigenvalue.

Suppose \(0<q<1/4\). We first move the information carried by
permutations of whole slots to the anchor. We can then choose the
physical positions of the columns of a Young diagram so that a common
set of \(N(1-2q)-o(N)\) slots contains only \(O(N^{2/3})\) exceptions
to the letter \(\phi\). A coherent search removes the exceptions at
sublinear cost.

\smallskip
\noindent\textit{Two commuting restrictions.}
Order the eigenvalues as \(r_1\ge\cdots\ge r_d\) with corresponding
orthonormal eigenvectors \(e_1=\phi,e_2,\ldots,e_d\). In Schur--Weyl
coordinates for the whole slots we have
\[
 \mathcal H^{\otimes N}=\bigoplus_{\lambda}U_\lambda\otimes V_\lambda,
 \qquad
 \pi(\sigma)=\bigoplus_{\lambda} I\otimes R_\lambda(\sigma).
\]
Here \(\lambda\) runs over partitions of \(N\) with at most \(d\) rows,
\(U_\lambda\) is the irreducible unitary group module of highest weight
\(\lambda\), and \(R_\lambda\) is the irreducible permutation
representation on \(V_\lambda\). We use these coordinates to describe
the maps. The laboratories need only implement the operations specified
below.

Put \(b=\lceil N^{2/3}\rceil\). Let \(T\) be the sum of sectors satisfying
\(\lvert\lambda_i-Nr_i\rvert\le b\) for every \(i\), padding with zero
rows. Within \(T\) let \(G\) impose the additional spectral restriction
\[
 \lvert M_\phi-N(1-q)\rvert\le b,\qquad
 M_\phi=\sum_{t=1}^{N}(|\phi\rangle\langle\phi|)_t .
\]
As \(M_\phi\) commutes with permutations, it acts on the \(U_\lambda\)
factors alone. In particular these restrictions commute. We claim that
\begin{equation}\label{eq:cluster-typical}
 \operatorname{tr}(P_G\rho^{\otimes N})=1-o(1),\qquad
 \log_2\dim T\le Nh+o(N),
\end{equation}
where \(P_G\) is the orthogonal projection onto \(G\).

The distribution of \(M_\phi\) is binomial with mean \(N(1-q)\),
so Chebyshev's inequality bounds its excluded mass by \(N/(4b^2)\).
For the diagram estimate we recall the spectrum bound
of \cite{KW,CM}. The Weyl dimension formula bounds
\(\dim U_\lambda\) by a polynomial in
\(N\) at fixed \(d\). A standard tableau is determined by the sets of
entries in its rows, so
\[
 d_\lambda=\dim V_\lambda\le\frac{N!}{\prod_i\lambda_i!}
 \le 2^{N H(\lambda/N)} .
\]
Here \(H\) is Shannon entropy in bits. Every weight \(m\) of
\(U_\lambda\) satisfies \(\sum_{i\le j}m_i\le\sum_{i\le j}\lambda_i\)
for all \(j\), with equality at \(d\). Partial summation against
\(\log_2 r_i\) gives \(r^m=\prod_i r_i^{m_i}\le r^\lambda\), also for
zero eigenvalues by continuity. These monomials are the eigenvalues
of \(\rho^{\otimes N}\) on the unitary group factor. Thus the
probability of sector \(\lambda\) is at most
\[
  d_\lambda\,\dim U_\lambda\,r^\lambda
  \le (N+1)^{O_d(1)}2^{-N D_{\rm KL}(\lambda/N\Vert r)} ,
\]
with relative entropy in bits. Outside \(T\), Pinsker's inequality
gives \(N D_{\rm KL}\ge c b^2/N\) for an absolute \(c>0\), which
dominates the logarithm of any polynomial. There are at most
\((N+1)^d\) sectors. Within \(T\), entropy continuity gives
\(H(\lambda/N)=h+o(1)\) uniformly, proving
\eqref{eq:cluster-typical}. All projections here are for the error
estimate only.

\smallskip
\noindent\textit{Transferring the permutation factor.}
For arbitrary prescribed unit vectors \(v_\lambda^0\in V_\lambda\),
we implement on \(T\) the isometry
\begin{equation}\label{eq:cluster-reset}
 B\colon |u\rangle|v\rangle\longmapsto
 |u\rangle|v_\lambda^0\rangle\otimes|\lambda\rangle_{F_0}|v\rangle_{F_2},
 \qquad u\in U_\lambda,\quad v\in V_\lambda ,
\end{equation}
with \(F_0,F_2\) at \(a\). In particular we must retain coherence
between different \(\lambda\)'s.

Average conjugation by \(\pi(\sigma)\) over all permutations on
\(\operatorname{End}(T)\), including the blocks between distinct
sectors. The real vector space of maps on Hermitian operators has
dimension \((\dim T)^4\). By Carath\'eodory's theorem the same average
is obtained with weights \(w_i>0\), \(\sum_iw_i=1\), on at most
\((\dim T)^4+1\) permutations \(\sigma_i\). The anchor prepares
\(\sum_i\sqrt{w_i}|i\rangle\) and copies the binary index coherently
into one blank register per other laboratory. It teleports each copy
on the corresponding edge, using at most \(4Nh+o(N)\) pairs there.
Controlled on its index, each laboratory permutes its own factors by
\(\sigma_i\). Together these actions implement \(\pi(\sigma_i)\).

Each remote laboratory measures its index in the Hadamard basis and
sends the result \(y\) to \(a\). The anchor cancels the factor
\((-1)^{i\cdot y}\) on its retained index. Each result is uniform and
every corrected branch gives the same state, since the anchor still
holds orthogonal index labels. This implements a controlled permutation
on arbitrary data and control, even with a reference. The inverse uses
fresh pairs and the inverse permutations with the same erasure.

With the prepared index this circuit dilates the permutation average.
By Schur orthogonality the average kills blocks between different sectors
and replaces \(V_\lambda\) by the maximally mixed state after tracing it
out. A second dilation is therefore
\[
 W\colon |u\rangle|v\rangle\longmapsto
 |u\rangle|\Phi_{d_\lambda}\rangle_{V_\lambda E_1}
 |\lambda\rangle_{E_0}|v\rangle_{E_2},\qquad
 |\Phi_s\rangle=s^{-1/2}\sum_{j=1}^s|j\rangle|j\rangle .
\]
The anchor alone can change the first dilation into \(W\). Indeed,
take the environment vectors obtained from input and physical output
basis elements in both dilations. Their Gram matrices coincide because
their entries are matrix elements of the same channel on matrix units.
The resulting isometry between spans extends to a unitary after local
padding. In particular \(E_1,E_2\) may each use the first \(d_\lambda\)
coordinates of a common space of dimension \(\max_\lambda d_\lambda\).

Now copy the sector label from \(E_0\) to \(F_0\), prepare
\(v_\lambda^0\) in \(F_2\) controlled by that label, and swap
\(E_2,F_2\). The physical and \(E\) registers in this summand contain
exactly \(W(|u\rangle|v_\lambda^0\rangle)\). Thus the full superposition
lies in the image of \(W\) tensored with the storage space. Undo the
environment unitary, the controlled permutation and the index
preparation. This gives \eqref{eq:cluster-reset} with clean workspace.
For \(B^{-1}\) on its image, apply \(W\), swap back, erase the
prescribed vector and copied label, then undo \(W\). Both directions
use two index transmissions per edge.

\smallskip
\noindent\textit{Common height-one columns.}
For each \(\lambda\) assign its columns to the physical slots with all
height-one columns first. Take the tensor product over columns of the
normalized alternating vectors \(e_1\wedge\cdots\wedge e_c\), where \(c\)
is the height of the column. The product has weight \(\lambda\) and
every raising operator kills it, since replacing a letter by an earlier
one repeats a letter in the same wedge. It is consequently a highest
weight vector in \(U_\lambda\) tensored with some unit \(v_\lambda^0\).
Use this choice in \eqref{eq:cluster-reset}. Collective unitaries
preserve alternation within columns, and their translates of the product
span \(U_\lambda\otimes v_\lambda^0\) by irreducibility. Thus every
eigenbasis string occurring in this copy contains at most one \(\phi\)
per tall column, even if the \(e_i\) are entangled across \(A\).

Every diagram in \(T\) has at least \(P\) height-one columns, where
\[
 P=\max\{0,\lfloor N(1-2q)-3b\rfloor\},\qquad
 \lambda_1-\lambda_2\ge N(1-2q)-2b .
\]
Indeed \(r_2\le q\). The map \(B\) preserves the physical count
\(M_\phi\). For a component of \(G\) with count \(m\), the \(\lambda_2\)
tall columns contain at most \(\lambda_2\) of these \(m\) letters.
Among all height-one slots at most
\((\lambda_1-\lambda_2)-(m-\lambda_2)=\lambda_1-m\le 2b\)
therefore differ from \(\phi\). In particular this bound holds on the
same first \(P\) slots in every sector.

\smallskip
\noindent\textit{Finding and replacing the exceptions.}
We use the coherent addressing procedure of
\cite[Appendix~B.2]{Chat} and descending exact searches as in
\cite[Sec.~2.1]{BHMT} and \cite[Lemma~2]{dGdW}.
The anchor can query an eigenbasis letter coherently at a cost of
\(O_D(\log(N+1))\) pairs per edge. It sends coherent copies of the
address, each laboratory swaps the addressed factor into a port, and
the ports are teleported to \(a\). On the complete slot the anchor
performs \(|e_i\rangle|z\rangle\mapsto|e_i\rangle|z\oplus i\rangle\)
in binary encoding, or a phase test for \(i\ne1\). It returns the
ports, the laboratories undo the swaps, and the address copies are
erased as above.

Put \(K=\min(P,2b)\). We find all exceptional addresses and their
letters by an exact search with \(K\) stages, skipping it if \(K=0\).
At stages \(j=K,K-1,\ldots,1\), search the \(P\) addresses for an
exception not yet recorded, assuming there are exactly \(j\) left.
Write \(\sin^2\alpha=j/P\) with \(0<\alpha\le\pi/2\). Choose the
least integer \(t\ge0\) with \(\beta=\pi/(4t+2)\le\alpha\). Use a
uniform address and a flag with active probability
\(\sin^2\beta/\sin^2\alpha\), marking only active hits. When the
assumed count is correct the initial marked amplitude has norm
\(\sin\beta\). Each Grover iteration reflects the marked component
and then reflects about the initial vector, rotating the two components
by \(2\beta\). After \(t\) iterations the marked probability is
\(\sin^2((2t+1)\beta)=1\), including \(t=0\) when \(j=P\).

Verify the proposed hit and append it only if it is new and genuine,
keeping all work coherent. If fewer than \(j\) exceptions remained,
every branch still has at most \(j-1\) afterwards. At equality the
certain hit gives the same conclusion. Thus every branch on a given
promised string produces the same sorted list of addresses and letters
after blank padding. Copy that list and reverse the entire search.
For each string the copy factors out before reversal, so the workspace
and phases clear also on superpositions. Since
\(\alpha\ge\sqrt{j/P}\), the least \(t\) is \(O(\sqrt{P/j})\).
Including verification and reversal, the query count is
\(O(\sum_{j=1}^K\sqrt{P/j}+K)=O(\sqrt{PK}+K)\).
With \(K\) more padded port exchanges, use each recorded letter \(i\)
to interchange \(e_i,e_1\) at its address, doing nothing on blanks.
The retained list makes these replacements reversible. The total cost
per edge is \(O_D(N^{5/6}\log(N+1))=o(N)\).

\smallskip
\noindent\textit{Local and distributed inverses.}
Gather the last \(N-P\) slots at \(a\). The distributed map just
constructed acts on \(G\) as
\[
 C|\eta\rangle=\phi_A^{\otimes P}\otimes J|\eta\rangle ,
\]
where \(J\) is an isometry into registers at \(a\), since the prefix
is fixed. To invert \(C\) on its image, distribute the tail, undo the
replacements, erase the list by recomputing it on the restored slots,
and apply \(B^{-1}\). Every inverse transmission uses fresh Bell pairs.

For the forward arrow in \eqref{eq:cluster-move}, keep the distributed
prefix in place. The anchor prepares another \(P\) copies of \(\phi\)
entirely locally and runs a local simulation of \(C^{-1}\) with these
and \(J|\eta\rangle\). This recovers the complete input at \(a\).
Prepare and distribute \(N-P\) further copies of \(\phi\). Conversely,
keep \(P\) of the given distributed copies and discard the rest. Run
\(C\) locally on the hosted input, discard its local fixed prefix, and
use the retained distributed copies with \(J|\eta\rangle\) in the
distributed inverse. Neither arrow requires storage from the other.
The identities on \(G\) extend by linearity to any exterior reference.

All message lengths are fixed in advance. Unitary padding or a
trace-preserving default completes the operations off their promised
subspaces. Replacing \(\xi\) by its normalized projection onto \(G\)
and then comparing outputs to the unprojected target costs at most
twice the projection trace distance by contractivity, hence \(o(1)\)
by \eqref{eq:cluster-typical}. The cost in either direction on each
star edge is at most
\[
 8Nh+2(N-P)\lceil\log_2 D\rceil+o(N)
 \le (8+4\lceil\log_2 D\rceil)Nh+o(N),
\]
since \(N-P\le 2Nq+O(N^{2/3})\) and \(q\le-\log_2(1-q)\le h\).
\end{proof}

For disjoint clusters we may apply Lemma~\ref{lem:extract} successively,
treating all other systems as the reference at each ideal step. The
errors add by contractivity. The anchors then share the full original
state, with one distributed factor \(\phi_A\) per nonsingleton cluster
and per copy. In particular the cost on an internal edge of \(A\) in
each direction is at most \(C_D S_A+o(1)\) per copy, with no charge
on edges between clusters. In the notation of Section~\ref{sec:fund},
if \(r_j\le\delta/(8LkC_D)\), take the classes of \(\mathcal P_j\).
For each star edge \(e\) in such a class \(A\),
\eqref{eq:clusterentropy} gives
\[
 C_D S_A\le C_D k H_{j+1}\le\frac{\delta H_j}{8L}
 \le\frac{\delta B_e}{8L}.
\]
Thus \eqref{eq:budget} covers both directions, including a return on
a common smaller number \(N'\le N\) of copies as \(N'\to\infty\).

\section{Sparse superpositions}\label{sec:sparse}

A small component of squared norm \(p\) may carry \(p\log(1/p)\)
bits through its location alone. Sending the locations explicitly
would use up those bits. We instead change coordinates on the lists
of locations, at a cost of order \(p\) per copy.

Fix a product basis with a distinguished word \(0\).
For each support \(S\) of size at least two, let \(G_S\) be the
state \((|0\cdots0\rangle+|1\cdots1\rangle)/\sqrt2\) on \(S\),
with trivial factors elsewhere. Suppose
\begin{equation}\label{eq:sparse}
 x=\sqrt{1-p}\,|0\rangle+\sum_{j=1}^J e^{i\theta_j}\sqrt{p_j}\,\chi_j,
 \qquad 0<p=\sum_j p_j\le 1/16 .
\end{equation}
Assume that every \(p_j>0\), that the supports \(S_j\) are
distinct and that each has at least two members. Fix an order on
these supports. We will obtain this representation by choosing
a nearest product vector as \(0\) in the proof of Theorem~\ref{thm:list}.
The unit vector \(\chi_j\) is a superposition of words with nonzero
letters precisely on \(S_j\). We call \(j\) a color. For instance,
the qutrit words \(110,220\) have the same color and remain coherent
in a single vector \(\chi_j\).

\begin{lemma}\label{lem:sparse}
Let \(v_j=1-\sum_{i<j}p_i\), \(r_j'=v_j h_2(p_j/v_j)\), where
\(h_2\) is the binary entropy, and put \(a_j=\max(0,\lfloor Nr_j'-N^{4/5}\rfloor)\).
In each direction one can convert between
\[
 x^{\otimes N}\qquad\text{and}\qquad
 \bigotimes_j G_{S_j}^{\otimes a_j}
\]
with vanishing error, using at most \(C_{\rm sp} Np+o_x(N)\) additional
Bell pairs on each link. Here \(C_{\rm sp}\) depends only on the format. The two supplies are separate.
\end{lemma}

Here GHZ stands for Greenberger--Horne--Zeilinger. To interpret the
rates, first specify the positions of color one, then the positions
of color two among the remaining positions, and so on. The entropy
chain rule gives \(\sum_j r_j'=H(1-p,p_1,\ldots,p_J)\).
The challenge is to remove one set of positions without sending all
of its indices to the other parties.

\subsection{Computing intersections coherently}
We need intersections of subsets of \([N]\) held at different sites.
We give the reversible version of sparse set intersection used here
(cf.\ \cite{HPZZ}). For two sets of size at most \(M=\lceil2Np\rceil\),
the cost is \(O(M+\log^2N)\) qubits with uniformly vanishing error.

In round \(l=0,1,\ldots\), each party should have at most
\(d_l=\lceil M2^{-l}\rceil\) elements absent from the other set.
Hash the elements independently into \(8M\) buckets using a fresh
public map independent of the input. The same map acts throughout
the superposition. The two occupancy strings have distance at most \(2d_l\).
With a fixed greedy coloring of the graph joining strings at distances
\(1,\ldots,4d_l\), the parties can exchange colors and recover each
other's string. Indeed, a ball of radius \(2d_l\) contains at most one
string of each color. At most \(\sum_{i=0}^{4d_l}\binom{8M}{i}\)
colors suffice, for a cost of \(O((1+l)d_l)\) bits.

Keep the elements in buckets occupied on both sides. Common elements
survive. Conditional on the other set's hashes, unmatched elements
survive independently with probability at most \(1/8\). The probability
of exceeding \(d_{l+1}\) on either side is at most \(2e^{-c d_l}\).
When \(d_l\le C\log N\), apply the same coloring argument to the actual
incidence strings of length \(N\), at cost \(O(\log^2 N)\).
Summing the costs and failure probabilities gives the assertion.

For a fixed tape, simulate the exchanges reversibly, XOR the answers
into targets and reverse the simulation. Padding and fixed defaults
on invalid inputs give an exact XOR of some function, even on failure.
For a superposition of inputs, possibly entangled with a reference,
the expected squared norm error is at most four times the worst
failure probability, since distinct input records remain orthogonal.
We can therefore compose a bounded number of calls by adding the
norm errors on their ideal inputs. Every communication schedule is
fixed in advance. Teleportation transmits each qubit for one Bell pair.

\subsection{Recovering the supports}
At each site separate the occupied positions from the stream of their
nonzero letters in increasing position order by a local basis change.
Denote the occupied set by \(U_a\) at laboratory \(a\).
For comparison, restrict to count vectors \(\mathbf m=(m_1,\ldots,m_J)\) with
\(|m_j-Np_j|\le N^{2/3}\), where \(m_j\) counts the positions of
color \(j\). By the multinomial law this removes \(o(1)\) squared
norm. The union of all occupied sets then has size at most \(M\)
for large \(N\).

Compute the pairwise intersections of the \(U_a\). A laboratory now
knows the entire support at each position it occupies. Locally copy
the incident position lists \(A_j\), undo the intersection computations
and clear \(U_a\) by taking the union of its incident lists. Sort the
nonzero streams by color and then by position. All parties of a
given color use the same ordering, giving the internal state
\(\bigotimes_j\chi_j^{\otimes m_j}\) by linearity. Only basis labels
were copied.

One holder per support copies its count coherently to all laboratories
at cost \(O_D(\log N)\). For \(m_0=N-\sum_jm_j\), the amplitude
of the normalized state for these counts is
\[
 e^{i\sum_jm_j\theta_j}
 \left(\frac{N!}{m_0!\prod_j m_j!}
        (1-p)^{m_0}\prod_jp_j^{m_j}\right)^{1/2}.
\]
For fixed counts the position state is uniform on disjoint tuples
\((A_1,\ldots,A_J)\), with each \(A_j\) recorded at all sites of \(S_j\).
Disjointness is the remaining obstacle to a product of shared labels.

\subsection{Removing exclusions one list at a time}
Set \(L_i=N-\sum_{a<i}m_a\). We want independent uniform \(m_i\)-subsets
\(V_i\) of \([L_i]\) at fixed counts. For each \(V_i\) define a bijection
\[
 F_i:[L_{i+1}]\longrightarrow [L_i]\setminus V_i
\]
by fixing every point outside \(V_i\) in its domain and matching the
remaining points, in order, to \((L_{i+1},L_i]\setminus V_i\).
The lists have equal lengths since \(L_{i+1}=L_i-m_i\).
Then
\begin{equation}\label{eq:liftlists}
 A_j=F_1\cdots F_{j-1}(V_j)
\end{equation}
is the required bijection. Indeed, after fixing the first \(j-1\)
coordinates the composition maps \([L_j]\) bijectively onto the
complement of all earlier \(A_i\).

Figure~\ref{fig:lift} shows why each update can be cheap. The only
positions that change are those in the intersection of the current
list with the forbidden set.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.88cm,y=.89cm,>=Stealth,font=\small]
\foreach \i in {1,...,9}{
  \node[font=\footnotesize] at (\i,2.3) {\(\i\)};
  \draw[black!55] (\i-.3,-.28) rectangle (\i+.3,.28);
}
\foreach \i in {1,...,6}
  \draw[black!55] (\i-.3,1.42) rectangle (\i+.3,1.98);
\draw[densely dashed,black!50] (6.5,-.42)--(6.5,2.5);
\foreach \i in {2,4,8}{
 \draw[ocher,thick] (\i-.16,-.16)--(\i+.16,.16)
                  (\i-.16,.16)--(\i+.16,-.16);}
\foreach \i in {1,4,6}\fill[ink] (\i,1.70) circle(3.35pt);
\foreach \i in {1,6,9}\fill[ink] (\i,0) circle(3.35pt);
\draw[->,black!60,densely dotted] (2,1.39) to[out=-35,in=145] (7,.31);
\foreach \i in {1,6}\draw[->,black!65] (\i,1.39)--(\i,.31);
\draw[->,ink,thick,preaction={draw=white,line width=3pt}]
 (4,1.39) to[out=-30,in=150] (9,.32);
\node[anchor=east] at (.4,1.7) {\(T\)};
\node[anchor=east] at (.4,0) {\(F_i(T)\)};
\node at (8,1.67) {tail};
\end{tikzpicture}
\caption{Removing \(V_i=\{2,4,8\}\) from nine positions. The crosses
mark forbidden positions. The map \(F_i\) sends \(2,4\) to \(7,9\),
respectively, and fixes \(1,3,5,6\). The dotted arrow shows
the image of the unoccupied position \(2\). Of the three occupied positions in \(T=\{1,4,6\}\),
only \(4\) moves.}
\label{fig:lift}
\end{figure}

During synthesis take \(j=J,\ldots,1\) and apply the factors in
\eqref{eq:liftlists} from right to left at each holder of color \(j\).
The earlier \(V_i\) are still in their original coordinates. One
holder of \(i\) can therefore supply the control. During extraction
take \(j=1,\ldots,J\), undoing \(F_1\) first. Each control needed has
already been recovered. The two supports need not meet.

Immediately before a forward step the current set
\(T=F_{i+1}\cdots F_{j-1}(V_j)\) is independent of \(V_i\) at fixed
counts and uniform on the \(m_j\)-subsets of \([L_{i+1}]\).
Indeed, lifting a uniform subset through a bijection onto the complement
of an independent uniform set gives a uniform subset on averaging.
This proves the claim inductively.

To apply \(F_i\), compute \(U=T\cap V_i\) at the two holders.
The holder of \(V_i\) sends \(W=F_i(U)\), so the other can write
\((T\setminus U)\cup W\) into a fresh target and undo the communication.
For the inverse, the current holder reads the high part \(W\) directly
and sends it to the holder of \(V_i\), who returns the low preimages
\(U\). XOR the recovered list into a target and clear the work.
Coincident holders need no communication.

Conditional on \(V_i\) the count \(|U|\) is hypergeometric with variance
at most its mean, which is at most
\(m_i m_j/L_{i+1}\le M^2/(N-M)<5Np^2\)
for large \(N\). Cap both lists at \(b=\lceil10Np^2\rceil\).
Overflow has probability \(o_x(1)\) for fixed \(p>0\). Each message
then fits in
\[
 \left\lceil\log\sum_{a=0}^b\binom Na\right\rceil+O(1)
 =O(Np^2\log(e/p))+o_x(N)=O(Np)+o_x(N)
\]
qubits. Define each capped function everywhere by fixed defaults.
Two XOR computations and a swap implement the update in place on
the good subspace, since the inverse erases the original list.
The entire circuit remains unitary on padded registers. The reverse
trajectory visits the same good tuples in reverse order. There are
only boundedly many steps at fixed format, so the norm errors from
overflows and intersection failures tend to zero in both directions.

\begin{proof}[Proof of Lemma~\ref{lem:sparse}]
The independent position alphabet for color \(j\) has size
\(M_j=\binom{L_j}{m_j}\). Uniformly on typical count vectors, Stirling's
bounds give \(\log M_j=Nr_j'+O_x(N^{2/3}+\log N)\), since each
occupied support and the vacuum have fixed positive probabilities.
Round \(M_j\) down to \(2^{a_j}d_j\), with
\(d_j=\lfloor M_j/2^{a_j}\rfloor\). This loses at most
\(2^{a_j}/M_j=o_x(1)\) of the mass and \(\log d_j=o_x(N)\).
Common local enumeration now factors the uniform label into \(a_j\)
binary GHZ states and a shared \(d_j\)-label. The overlap of uniform
vectors on nested sets is the square root of the retained fraction.
Orthogonality of the count records therefore gives \(o_x(1)\) norm
change for the whole superposition. The binary factors are identical
at every retained count vector. The encoder can discard everything else.

For the inverse, one laboratory prepares the normalized typical
superposition with the count vector amplitudes above, including their phases.
It distributes coherent basis records and prepares the residual shared
labels controlled by the count vector. The largest padded registers cost
\(o_x(N)\) qubits per link. Combine these labels with the given GHZ states. Before applying
\eqref{eq:liftlists}, compare with the same superposition of count
vectors on the full alphabets. The trace distance is at most
\(\bigl(\sup_{\mathbf m}\sum_j 2^{a_j}/M_j\bigr)^{1/2}=o_x(1)\),
where \(\mathbf m\) ranges over the typical counts. This follows
by multiplying the retained fractions for each count vector.
By contractivity we can analyze the rest of the circuit on the full
alphabets, where the uniformity used in the overflow estimate holds
exactly. Apply \eqref{eq:liftlists}. One holder of each color prepares
\(m_j\) copies of \(\chi_j\) padded to \(M\) with product blanks and
teleports exactly \(M\) registers to each other holder. Controlled
permutations insert the first \(m_j\) entries in position order,
leaving the spare registers blank. This costs \(O_D(Np)+o_x(N)\)
per link.

Finally one holder of each list recomputes its count, sends temporary
copies to XOR-erase the distributed count records and takes the copies
back for uncomputation. Reverse the support computation and restore
the physical words. All auxiliary registers are now clear on the
comparison state. Neither the lengths of the messages nor the Bell
charges reveal the coherent count vector.
\end{proof}

\section{Interpolation with a supply of Bell pairs}\label{sec:midpoint}

To replace a state on a smooth curve by copies of its two neighbors,
one could rotate each copy separately. At spacing \(h\) this gives a
cost bound of \(O(h)\) per copy. Pairing the copies cancels the first variation
in the part symmetric under interchange. The antisymmetric part has
squared norm of order at most \(h^2\). We will pay for its positions at
their binary entropy rate.

Fix a star on the \(k\) laboratories and call its center the hub.
All transmissions below use teleportation. A double arrow denotes two
LOCC protocols, each starting with the indicated ideal input and its own
supply of Bell pairs. The trace distance to the whole output tends to
zero in each direction. We use \(h_2(p)\) for the binary entropy in bits.

\begin{lemma}[Midpoint interpolation]\label{lem:midpoint}
Let \(\psi\) be a known \(C^2\) map from a convex region in a real
Euclidean space to unit vectors in the fixed format \(\mathbf d\).
Suppose its first and second derivatives have norm at most \(K\).
For a segment \([a-v,a+v]\) in this region put \(r=\|v\|\) and
\[
 z=\psi(a-v)\otimes\psi(a+v),\qquad
 p=\frac{1-|\langle\psi(a-v),\psi(a+v)\rangle|^2}{2}.
\]
For \(r\) sufficiently small, the conversions
\[
 \psi(a)^{\otimes 2M}\quad\longleftrightarrow\quad z^{\otimes M}
\]
each use at most \(M(h_2(p)+Cr^2)+o(M)\) Bell pairs on each star
edge. The cost per copy of \(z\) is thus \(O(r^2\log(e/r))\) in the
limit, with zero cost at \(r=0\). The constants and the threshold
depend only on \(\mathbf d,K\). The limit is for each fixed map and
segment. No lower bound on cut entropies is required.
\end{lemma}

\begin{proof}
Let \(S_i\) swap the two registers at laboratory \(i\).
The full swap \(S=\bigotimes_i S_i\) has expectation \(1-2p\) on
\(z\). Taking the normalized projections onto its two eigenspaces gives
\[
 z=\sqrt{1-p}\,u+\sqrt p\,w,\qquad Su=u,\quad Sw=-w,
\]
where we omit \(w\) if \(p=0\). To see the cancellation, write
\(x=\psi(a)\) and \(y=\mathrm d\psi_a(v)\). Then
\[
 z=x^{\otimes 2}+x\otimes y-y\otimes x+O(r^2).
\]
The linear term is odd. Hence \(p=\|(I-S)z/2\|^2=O(r^2)\), and
normalizing \((I+S)z/2\) gives \(\|u-x^{\otimes 2}\|=O(r^2)\).

\paragraph{Small rotations.}
We first explain why moving between the two even states costs
\(O(r^2)\) per pair. We use the angle doubling method for weak
multipartite gates \cite{CDKL,Berry} and give the details for a fixed
supply on each edge.

Two unit vectors at small distance \(\varrho\) can be aligned in phase
and then taken one to the other by a plane rotation \(V\) with
\(\|V-I\|_{\rm op}\le\varrho\). Indeed, on their span the operator
distance is the chord length, and the rotation fixes the orthogonal
complement. Embed the local spaces into qubits and extend \(V\) by
the identity. For all Hermitian Pauli strings \(P_j\), including the
identity, the differential at zero of
\[
 (s_j)_j\longmapsto\prod_j \exp(i s_jP_j)
\]
takes the coordinate basis to a real basis of the unitary tangent
space. The inverse function theorem gives an exact factorization of
\(V\) with \(\sum_j|s_j|=O_{\mathbf d}(\varrho)\). Here the dimension
is fixed, also when each party holds a pair of registers.

For a factor \(e^{isP}\), \(0<|s|<1\), distribute the control state
\(\cos s\,|0\rangle^{\otimes k}+i\sin s\,|1\rangle^{\otimes k}\).
Each party applies its factor of \(P\) controlled by its qubit and
measures that qubit in the \(X\) basis. An outcome of parity
\(\sigma\) acts on the data by
\(2^{-k/2}\exp(i(-1)^\sigma sP)\). The signs are independent fair
coins even conditional on past outcomes and with a reference entangled
with the data. After \(j\) minus signs the angle applied is
\(-(2^j-1)s\), so we request \(2^js\). At the first \(J\) such that
\(2^J|s|\ge1\), gather the remaining data at the hub, apply the
correction there and send the registers back. This costs a bounded
number of pairs per remaining instance. Zero angles require no action.

For \(M\) instances reserve at stage \(j\), including \(J\), at most
\(\lceil M2^{-j}+M^{2/3}\rceil\) places. With ideal controls the
uncapped count is binomial with mean \(M2^{-j}\), so overflow at
any stage has probability \(o(1)\). On overflow output a default
block. For \(j<J\) the hub prepares the whole control batch by
restricting its common binary string to a typical set and normalizing.
For a batch of size \(m\) the string law is Bernoulli product with
parameter \(\sin^2(2^js)\). A set of mass \(1-o(1)\) has log size
at most \(m h_2(\sin^2(2^js))+o(m)\), by an \(m^{2/3}\) window
on the negative log probability. The hub keeps the phases in the
amplitudes, copies the basis index coherently to one register per
spoke and teleports these registers. Local expansion gives the
restricted batch. Its trace distance from the ideal batch is the
square root of the omitted mass.

There are finitely many stages at fixed \(s\). Comparing all batches
before the adaptive protocol, contractivity adds only \(o(1)\) error.
Thus the limiting cost per invocation on each edge is at most
\[
 \sum_{j<J}2^{-j}h_2(\sin^2(2^js))+O_{\mathbf d}(2^{-J})
     =O_{\mathbf d}(|s|).
\]
Indeed \(h_2(\sin^2 b)\le b^2\log(e/b^2)\) for \(0<b\le1\).
After division by \(|s|\), the term with \(b=2^j|s|\) is at most
a constant times \(2^{j-J}(1+J-j)\). Summing over the fixed list of
Pauli factors proves the asserted rotation cost in either direction.

\paragraph{Removing the odd pairs.}
It remains to convert \(z^{\otimes M}\) to \(u^{\otimes M}\)
and back. Assume \(p>0\), since otherwise they coincide. For a binary
string \(b\) of length \(M\) let \(U_b\) have factor \(w\) at the
ones and \(u\) elsewhere. The \(U_b\) are orthonormal, and
\[
 z^{\otimes M}=\sum_b\sqrt{P_b}\,U_b,\qquad
 P_b=p^{|b|}(1-p)^{M-|b|},
\]
where \(|b|\) counts ones. Take the set \(T\) on which
\(-\log P_b\le M h_2(p)+M^{2/3}\) and
\(|b|\le B=\min\{M,\lceil Mp+M^{2/3}\rceil\}\). It has mass \(1-o(1)\).
For a uniform binary matrix \(A\) with \(M\) columns and
\(m=\lceil M h_2(p)+2M^{2/3}\rceil\) rows, the probability that
a given \(b\in T\) shares its syndrome \(Ab\) with another member
of \(T\) is at most \(|T|2^{-m}\le 2^{-M^{2/3}}\). Fix a matrix for
which the total mass of such collisions is at most this bound.

For each row \(f\) prepare one binary GHZ state at a cost of one
Bell pair per edge. Use its local qubits to control the local swaps
at positions with \(f_j=1\), and measure the controls in the \(X\)
basis. Writing \(S^{(j)}\) for the full swap on pair \(j\), the
Kraus operator for any given outcome of parity \(\sigma\) is
\[
 2^{-(k+1)/2}\bigg(I+(-1)^\sigma\prod_{j:f_j=1} S^{(j)}\bigg).
\]
These commuting tests reveal precisely \(Ab\) on \(U_b\).
For analysis, project the input onto the span of the uniquely
decodable strings in \(T\) and normalize. The trace distance changes
by \(o(1)\). On this input each syndrome singles out one \(U_b\).
Discard the odd pairs, prepare \(u\)'s at the hub and distribute them
to their positions. On edge \(i\) from the hub to a spoke of local
dimension \(d_i\) the total cost is at most
\(m+B\lceil\log(d_i^2)\rceil\). The actual protocol uses the same
decoder, with a default output if there is no unique match in \(T\).
It respects this cap on every branch and has vanishing error by
contractivity.

\paragraph{Inserting the odd pairs.}
In this direction the positions must remain coherent. The hub prepares
\[
 \sum_{b\in T}\sqrt{P_b/P(T)}\,|b\rangle
\]
and computes an injective index \(\iota(b)\) of length
\(m'=\lceil\log |T|\rceil\). It teleports a coherent basis copy of
the index to each spoke. All parties decode \(b\) reversibly and
permute the pairs to put the ones first in their original order.
Each spoke sends exactly \(B\) paired registers to the hub, padding
with even pairs. The hub applies a unitary taking \(u\) to \(w\)
on the first \(|b|\) complete pairs, controlled by \(b\), and returns
all \(B\) registers per spoke. The fixed lengths and corrected
teleportations preserve the superposition.

Undo the permutations and erase all local work registers except for
the hub string \(b\) and the spoke indices. Measure the latter in the
\(X\) basis. If \(c\) is the sum modulo two of the reported strings,
the phase is \((-1)^{c\cdot\iota(b)}\). The hub cancels it while it
still holds \(b\), since the indexing can be nonlinear. This leaves
\[
 \sum_{b\in T}\sqrt{P_b/P(T)}\,|b\rangle U_b .
\]
Measure the full hub string in the \(X\) basis, obtaining \(q\).
Its phase \((-1)^{q\cdot b}\) is now linear in the exponent and is
cancelled by applying the local swaps at all positions with \(q_j=1\).
Every outcome gives the normalized restriction of \(z^{\otimes M}\)
to \(T\), at trace distance \(\sqrt{1-P(T)}\) from the target.
The cost on edge \(i\) is at most \(m'+2B\lceil\log(d_i^2)\rceil\).

In either direction the position and replacement costs are at most
\(M(h_2(p)+O_{\mathbf d}(p))+o(M)\). Adding the even rotation and
using \(p=O(r^2)\) proves the lemma.
\end{proof}

\begin{lemma}[Interpolation on a box]\label{lem:corners}
Let \(\psi\) satisfy the hypotheses of Lemma~\ref{lem:midpoint} on
a \(q\)-dimensional box with side lengths at most \(2h\), for
sufficiently small \(h>0\). Write \(\theta_i\) for the fractional
position of \(a\) along side \(i\). Index the vertices \(a_b\) by
\(b\in\{0,1\}^q\), with \(1\) indicating the upper endpoint. There
are deterministic nonnegative integers
\[
 n_b=N\prod_{i:b_i=0}(1-\theta_i)
          \prod_{i:b_i=1}\theta_i+O(1),\qquad \sum_b n_b=N,
\]
chosen before the protocol, such that
\[
 \psi(a)^{\otimes N}\quad\longleftrightarrow\quad
       \bigotimes_b\psi(a_b)^{\otimes n_b}
\]
costs at most \(CqNh^2\log(e/h)+o(N)\) Bell pairs per star edge in
each direction. Here \(C\) depends only on the format and derivative
bounds. The limit is at fixed box, map and point.
\end{lemma}

\begin{proof}
A box consisting of a point needs no conversion. For an interval,
use fractional coordinates in the original interval throughout.
A position \(\theta\) is the midpoint of
\(0,2\theta\) if \(\theta\le 1/2\), and of \(2\theta-1,1\) otherwise.
Apply Lemma~\ref{lem:midpoint} to pairs at this position. Set aside
the copies at the indicated endpoint and repeat on the other half,
stopping at any exact endpoint. It is the population still to be
split that halves at each step. For example, starting at \(1/3\)
the unresolved position alternates between \(1/3\) and \(2/3\),
with the same span at each step.

Put \(R=\lceil\log(1/h)\rceil\). Start with the largest multiple of
\(2^R\) at most \(N\). After \(R\) splits divide the remaining copies
between the two endpoints by rounding their barycentric proportions.
Rotate them individually at cost \(O(h)\) per copy by the small
rotation argument. Treat the initial remainder of fewer than \(2^R\)
copies by rounding its proportions and preparing the required states
directly at the hub. This costs \(O_h(1)\) at fixed format, also in
reverse. Every split preserves the sum of the fractional coordinates,
so the upper endpoint count is \(N\theta+O(1)\). Zero weights receive
zero copies.

At level \(j\) there are at most \(N2^{-j-1}\) pairs, each with
half-span at most \(h\). Hence the cost per initial copy on each edge
in either direction is bounded by
\[
 C\sum_{j=0}^{R-1} 2^{-j-1}h^2\log(e/h)
       +O(2^{-R}h)+o(1)=O(h^2\log(e/h))+o(1).
\]
The decoder uses the same integer allocations in reverse order,
applying the reverse conversion at each step.

Now split one coordinate at a time in every group already formed.
Each coordinate accounts for \(N\) copies in total. The finitely
many roundings give the stated product weights with bounded errors.
At fixed parameters each batch of positive limiting proportion grows
linearly, and bounded batches can be sent directly. The errors add
by contractivity along the ideal sequence in either direction.
\end{proof}

The interval argument also applies to a fixed finite convex
combination of parameter points of diameter at most \(2h\) in the
smooth region. Omit zero weights and partition the points recursively
into two nonempty groups. At each split the current barycenter lies
on the segment joining the two group barycenters, with proportions
given by their relative weights. Each level costs
\(O(Nh^2\log(e/h))+o(N)\) per edge, and rounding changes each final
count by a bounded amount.

In applying Lemma~\ref{lem:corners} we choose the mesh so that
\(Cq h^2\log(e/h)\le\delta B_e/(8L)\) on every star edge.
The return allowance in \eqref{eq:budget} then pays for the reverse
conversion even if a vertex has a zero cut.

\section{A cover by interpolation cells}\label{sec:cover}

The smallest cut determines how fine the interpolation cells must be.
Using that resolution everywhere would be wasteful. At each larger
scale the source is close to a product over clusters, so we can restrict
the next covering step to that product set. We first show why the
dimension \(m(A)\) controls the count even near a state with extra
local symmetries.

\subsection{Uniform covering modulo local unitaries}
For an orthogonal action of a compact Lie group \(K\) on a real
Euclidean space \(V\), write
\[
 d_K(x,y)=\min_{\kappa\in K}\|x-\kappa y\|
\]
for the distance of two orbits. For complex state spaces we use the
real part of the Hilbert inner product.

\begin{lemma}\label{lem:orbit-cover}
Put \(M=\dim V\), \(g=\max_y\dim Ky\) and \(m=M-1-g\). In the orbit
space of the unit sphere, each ball of radius \(R\) is covered by at
most \(C_M(R/r)^m\) balls of radius \(0<r\le R\). If \(R\le1/2\),
there is a single real \(m\)-plane \(W_x\subset x^\perp\) for the ball
about \(Kx\) such that every orbit in the ball has a representative
\begin{equation}\label{eq:orbit-chart}
 y_x(w)=\sqrt{1-\|w\|^2}\,x+w,\qquad w\in W_x,\quad \|w\|\le R .
\end{equation}
\end{lemma}

\begin{proof}
Let \(G=K_x\) be the stabilizer of \(x\), acting on the normal space
\(N_x=(T_x(Kx))^\perp\). We claim that
\begin{equation}\label{eq:normal-rank}
 \max_{v\in N_x}\dim Gv=g-\dim Kx .
\end{equation}
Indeed the points of orbit dimension \(g\) are dense, since the matrix
of the infinitesimal action at a point has entries linear in that point
and some minor of order \(g\) is a nonzero polynomial when \(g>0\).
For \(g=0\) every point has maximal orbit dimension. The compact smooth
orbit \(Kx\) has a tubular neighborhood in which nearest points are
unique. Take a point of orbit dimension \(g\) there and translate it
by \(K\) so its nearest point is \(x\). Write it as \(x+v\), with
\(v\in N_x\). Any element fixing \(x+v\) fixes its nearest point, so
\(K_{x+v}=G_v\). Subtracting stabilizer dimensions gives
\(\dim Gv=g-\dim Kx\). Conversely for any \(v\in N_x\), sufficiently
short normal displacements \(x+sv\), \(s>0\), have nearest point
\(x\). Thus \(K_{x+sv}=G_v\), giving the reverse bound. The radius
of this neighborhood need not be uniform in \(x\).

Fix \(v\) attaining \eqref{eq:normal-rank}. For any unit \(y\), align
it to minimize \(\|y-x\|\). First variation along \(Kx\) gives
\(z=y-x\in N_x\). Next maximize \(\langle\gamma z,v\rangle\) over
\(\gamma\in G\). Since infinitesimal generators are skew-adjoint,
the maximizer satisfies \(\gamma z\perp T_v(Gv)\). This second
alignment preserves the distance to \(x\). Both \(x\) and the new
representative \(x+\gamma z\) lie in
\[
 L_x=N_x\cap T_v(Gv)^\perp,\qquad \dim L_x=M-g=m+1 .
\]
Here \(x\perp T_v(Gv)\) since \(G\) fixes \(x\). For \(R\le1/2\),
orthogonal projection onto \(W_x=L_x\cap x^\perp\) gives
\eqref{eq:orbit-chart}, since the component along \(x\) is positive.
The map in \eqref{eq:orbit-chart} has uniformly bounded first and
second derivatives on \(\|w\|\le1/2\). A Euclidean net gives the
claimed count. For \(R>1/2\) the same alignment still puts representatives
on the unit sphere in \(L_x\), which admits a cover of size
\(O_M(\max\{1,r^{-m}\})\) by finitely many spherical charts.
\end{proof}

Write \(d\) for orbit distance under all sitewise unitaries and \(d_A\)
for its counterpart on block \(A\). Let \(\mathcal X(\mathcal P)\)
be the set of products of unit vectors over the blocks of a partition
\(\mathcal P\). Maximizing each overlap separately, including its phase,
gives
\[
 d^2\Bigl(\bigotimes_A u_A,\bigotimes_A v_A\Bigr)
 =2\left(1-\prod_{A\in\mathcal P}
       \bigl(1-\tfrac12d_A(u_A,v_A)^2\bigr)\right).
\]
This lies between the maximum and the sum of the squared component
distances. Hence the part of \(\mathcal X(\mathcal P)\) in any ambient
orbit ball of radius \(R\) admits an \(r\)-net of size
\begin{equation}\label{eq:product-net}
 O_{\mathbf d}\bigl((R/r)^{m(\mathcal P)}\bigr),\qquad 0<r\le R .
\end{equation}
Indeed choose one product in the intersection if nonempty. Every other
product lies within \(2R\) in each component. Apply
Lemma~\ref{lem:orbit-cover} at radius \(r/\sqrt{k}\) in each component
and take products of the centers.

\subsection{From the cut scales to the cells}
Write \(\mathcal P_0\) for the singleton partition and use the levels
and partitions of Section~\ref{sec:fund}. Set \(p\) equal to one minus
the largest squared overlap of \(x\) with a fully product vector and
put \(f(p)=p\log_2(e/p)\). The following statement isolates the
estimates on \(x\) needed for this part of the construction.

\begin{proposition}\label{prop:cover}
Fix \(k\ge3\) and positive constants \(c_0,C_0,A_D\) depending only
on the format. Consider pure sources with all cuts positive satisfying
\begin{align}
 r_j&\ge c_0\varepsilon\quad(1\le j<\ell),&
 \log_2(e/p)&<A_D/(\varepsilon t),\label{eq:cell-range}\\
 B_e&\ge c_0 t f(p)\quad\text{on every edge},&
 d(x,\mathcal X(\mathcal P_j))&\le C_0\sqrt{p t_{j+1}}
       \quad(0\le j<\ell).\label{eq:cell-near}
\end{align}
There is a list of \(O_{\mathbf d}(\varepsilon^{-a_{\mathbf d}})\)
corner states, fixed independently of \(x,N\), that permits conversion
in both directions between \(x^{\otimes N}\) and a product of \(N\)
list entries. The counts are deterministic given \(x,N\). Each
direction uses the allowance \eqref{eq:budget} on a fixed star and
has vanishing whole-output error on its ideal input as \(N\to\infty\)
at fixed source and loss.
\end{proposition}

\begin{proof}
Fix a partition chain, set \(m_j=m(\mathcal P_j)\) for \(1\le j\le\ell\)
and group sources by dyadic intervals
\((\bar r_j/2,\bar r_j]\) for the ratios and
\((\bar p/2,\bar p]\) for \(p\), with \(\bar p=2^{-s}\), \(s\ge0\).
Put
\[
 \bar t_j=\prod_{i<j}\bar r_i,\qquad \bar t=\bar t_\ell,\qquad
 R_j=\sqrt{\bar p\,\bar t_j}\quad(1\le j\le\ell).
\]
Thus \(t_j\le\bar t_j\le2^{j-1}t_j\). The upper endpoints enlarge
the radii in \eqref{eq:cell-near} while increasing the quantities
\(p t_j\) by at most a format constant.

Start with the single orbit of fully product vectors. By
\eqref{eq:cell-near} it covers the sources within \(C_0R_1\).
At step \(j<\ell\) take a center covering sources within
\((C_0+1)R_j\). Each such source has a product over \(\mathcal P_j\)
within \(C_0 R_{j+1}\), hence within \((2C_0+1)R_j\) of the center.
Cover this part of the product set at radius \(R_{j+1}\). By
\eqref{eq:product-net} this takes at most
\[
 C_{\mathbf d}(R_j/R_{j+1})^{m_j}
 = C_{\mathbf d}\bar r_j^{-m_j/2}
\]
centers per previous center. They cover the sources within
\((C_0+1)R_{j+1}\), as required for the next step.

The final partition has one block. Set \(m=m_\ell\) and choose
\begin{equation}\label{eq:cell-width}
 u=\frac1{\varepsilon\bar t},\qquad
 \Lambda=\log_2(eu),\qquad
 \Delta^2=\frac{\gamma\,\bar p}{u(1+\Lambda/(s+1))},
\end{equation}
with \(\gamma>0\) sufficiently small depending only on the format.
In each final ball take a net of radius \(\Delta\). At each center
use \eqref{eq:orbit-chart} in orthonormal coordinates, enclosing the
parameter ball in \([-\Delta,\Delta]^m\). Since
\(\Delta^2\le\gamma\varepsilon\), we can ensure
\(\sqrt m\,\Delta\le1/2\) and the smallness condition in
Lemma~\ref{lem:corners} simultaneously. Include the images of all
\(2^m\) corners. When \(m=0\) just include the center. All nets,
planes and corners can be fixed for the bins before the source is
known.

Align the source by local unitaries to a representative in the
chosen cell. Only the map \eqref{eq:orbit-chart} on the cube needs
uniform derivative bounds. The choice of alignment may be discontinuous.
Apply Lemma~\ref{lem:corners} with its prescribed counts,
reversing the conversion and undoing the alignment on return.
The logarithm in the per-copy cost satisfies
\[
 \log_2(e/\Delta)\le C\bigl(s+1+\Lambda+\log_2(1/\gamma)\bigr).
\]
Consequently the cost on each star edge in each direction, up to
\(o(1)\), is at most
\begin{align*}
 C_{\mathbf d}\Delta^2\log_2(e/\Delta)
 &\le C'_{\mathbf d}\gamma(1+\log_2(1/\gamma))
        \,\varepsilon\bar t\,\bar p(s+1)\\
 &\le C''_{\mathbf d}\gamma(1+\log_2(1/\gamma))
        \,\varepsilon t f(p).
\end{align*}
The first bound uses \((s+1+\Lambda)/(1+\Lambda/(s+1))=s+1\),
and the second uses \(\bar p\le2p\) and \(s\le\log_2(1/p)\).
The constants are independent of \(\gamma\le1\). By
\eqref{eq:cell-near} we can decrease \(\gamma\) once more so the
last expression is at most \(\delta B_e/(8L)\) for every used edge.
This pays for the decoder from its separate supply regardless of the
cut entropies of the corners.

It remains to count the union. For fixed bins the last net and its
corners cost a factor
\[
 O_{\mathbf d}\bigl((R_\ell/\Delta)^m\bigr)
 =O_{\mathbf d}\bigl(\varepsilon^{-m/2}
                 (1+\Lambda/(s+1))^{m/2}\bigr).
\]
For fixed ratio bins, \eqref{eq:cell-range} implies \(s=O_{\mathbf d}(u)\)
since \(\bar t/t\le2^{\ell-1}\). For \(s+1\ge\Lambda\) the
parenthesis is bounded. For \(s+1<\Lambda\) the sum of its powers
is \(O_{\mathbf d}((1+\Lambda)^{1+m/2})=O_{\mathbf d}(u)\).
Thus summing over \(s\) and including the earlier steps gives at most
\[
 C_{\mathbf d}\varepsilon^{-1-m/2}
        \prod_{j<\ell}\bar r_j^{-1-m_j/2}
\]
types. The extra inverse ratio in each factor comes from
\(u=\varepsilon^{-1}\prod_{j<\ell}\bar r_j^{-1}\).
Each dyadic sum down to \(c_0\varepsilon\) is geometric with positive
exponent, even for \(m_j=0\). This gives the exponent
\(\ell+\tfrac12\sum_{j=1}^{\ell}m_j\), including \(\ell=1\) by
the empty product convention. Refining any simultaneous merges into
binary ones retains all the original partitions and adds nonnegative
terms. The exponent is therefore at most \(a_{\mathbf d}\), and
there are only finitely many chains.
\end{proof}

For instance, consider three qubits with \(B_{12}>B_{13}=B_{23}>0\).
Write \(r=B_{13}/B_{12}\). At a fixed scale of \(p\) the first
refinement reduces the radius from order \(\sqrt p\) to order
\(\sqrt{pr}\) near the product of a pair and a singleton.
The pair has one Schmidt parameter, so this costs \(O(r^{-1/2})\)
centers. The final chart has dimension five. After summing the
\(p\)-shells, a bin with upper endpoint \(\bar r\) thus costs
\(O(\varepsilon^{-7/2}\bar r^{-3/2})\). Summing down to
\(\bar r\asymp\varepsilon\) gives \(O(\varepsilon^{-5})\).

\subsection{Recursive calls and small formats}
The same exponent bounds the lists for smaller systems in the
induction. For a subset of sites, keep the omitted sites singleton
through its merge chain, then append the remaining merges. Singletons
contribute zero. For a system with each cluster hosted at one site,
first merge within each cluster and then lift the chain on the hosts.
On each resulting block, the unitary groups of the hosts contain the
original sitewise actions. The ambient dimension is unchanged, so the
larger group can only decrease the codimension of a largest orbit.
Thus the lifted chain contributes at least the exponent for the
hosts. Systems with at most two sites have exponent zero. Taking a
finite union over partitions and replacing \(\varepsilon\) by
\(\varepsilon/4\) in the smaller systems changes only the constant.

Carteret, Higuchi and Sudbery~\cite[Corollaries 1 and 3]{CHS} give
the generic local orbit dimensions. We check the ranks used in
Theorem~\ref{thm:list} directly.
On two sites the Schmidt probabilities give
\(m=\min(d_1,d_2)-1\). Indeed at full Schmidt rank with distinct
positive coefficients the infinitesimal stabilizer consists of
opposite phases on paired coordinates and arbitrary rotations on
the unused complement. Such states are dense.

For \(k=3,4\) qubits take a state supported on the all-zero word and
every word of weight two, with all these coefficients nonzero and
the all-zero probability greater than \(1/2\). Its one-site marginals
are diagonal with distinct eigenvalues, so infinitesimal stabilizers
are diagonal. The all-zero word fixes the total phase and every pair
imposes \(\theta_i+\theta_j=0\) on the relative phases. A triangle
forces all phases to vanish. Only the scalar kernel remains, giving
maximal orbit rank \(4k-(k-1)=3k+1\), hence \(m=5,18\), respectively.

For \((4,2,2)\) purify on the four-dimensional site the two-qubit
density matrix
\[
 \tfrac14(I+\alpha Z\otimes I+\beta I\otimes Z+\gamma X\otimes X),
\]
where \(X,Z\) are Pauli matrices and the three real coefficients are
nonzero with sum of absolute values less than one. The singleton
spectra again force diagonal generators on the qubits. The coherences
\(00,11\) and \(01,10\) force the sum and difference of their relative
phases to vanish. Full rank makes the purification matrix invertible,
so the action at the remaining site is scalar too. The orbit rank
is \(16+4+4-2=22\), giving \(m=31-22=9\).

The first pair in each chain contributes \(1\). On four qubits the
next partition contributes \(5\) for a triple and a singleton or \(2\)
for two pairs. Thus
\[
 a_{(2,2,2)}=2+\tfrac{1+5}{2}=5,\qquad
 a_{(4,2,2)}=2+\tfrac{1+9}{2}=7,\qquad
 a_{(2,2,2,2)}=3+\tfrac{1+5+18}{2}=15 .
\]

\section{Proof of Theorem~\ref{thm:list}}

\begin{proof}
We induct on the number \(k\) of nontrivial sites. With at most one
site, local preparation suffices. With two sites we use only the Bell
pair, by concentration and dilution \cite[Secs.~II--III and V]{BBPS}.
Indeed, if the Schmidt entropy \(S\) is positive, choose \(0<\eta<S\)
so that \((S-\eta)/(S+\eta)>1-\varepsilon\). Distill
\(m=\lfloor n(S-\eta)\rfloor\) pairs by Lemma~\ref{lem:fund}.
To recover \(l=\lfloor m/(S+\eta)\rfloor\) copies, one party prepares
the normalized truncation to the Schmidt strings of probability at
least \(2^{-l(S+\eta)}\) and teleports the other party's index.
The strings have total probability tending to one and number at most
\(2^m\). When \(S=0\) both parties prepare their factors locally.

Suppose \(k\ge3\). The list contains every \(G_S\) of
Section~\ref{sec:sparse}, including all Bell pairs, and the corners of
Proposition~\ref{prop:cover} for the format constants chosen below.
For each partition with at least two blocks and at least one
nonsingleton, include the inductive list for each nonsingleton block
on its original sites. Also include the list for the system with one
site per block \(A\), of dimension \(\prod_{i\in A}d_i\), held at its
least-labeled member. Use tolerance \(\delta=\varepsilon/4\) in all
these calls.
Each system has fewer than \(k\) sites. Extend types trivially on
omitted sites. We take a union of lists, since inventories used
together contribute their individual types. When types coincide,
add their counts and use the prescribed allocation to split them
again on decoding. By Section~\ref{sec:cover} this union has size
\(O_{\mathbf d}(\varepsilon^{-a_{\mathbf d}})\), with the exponents
in \eqref{eq:exponent} and in particular \(5,15\) for three and four
qubits. All choices defining the list precede the choice of \(x,n\).

If some \(B_{ab}=0\), Section~\ref{sec:fund} factors \(x\) exactly over
the classes of positive edges. Run the induction separately on the
nonsingleton factors and prepare singleton factors locally. Trim all
outputs to the smallest recovered count, capped at \(n\). The finitely
many lower rate bounds give a common lower rate of \(1-\delta\).
If all classes are singletons, recover \(n\) copies locally.

Henceforth every cut has positive entropy. Use the levels of
Section~\ref{sec:fund} and put \(N=\lfloor(1-\delta)n\rfloor\).
Whenever we use \eqref{eq:budget}, we distill the two allowances
there from disjoint batches of the remaining copies, one batch per
edge. The encoder spends its allowance and includes the decoder's
Bell pairs in the intermediate product.

\smallskip
\noindent\textit{A gap between consecutive levels.}
Let \(C_{\rm ext}=8+4\lceil\log_2 D\rceil\).
If some \(r_j\le\delta/(8LkC_{\rm ext})\), take the classes of
\(\mathcal P_j\). Since \(1\le j<\ell\), this partition occurs in
the list construction. By Lemma~\ref{lem:extract} and the estimate
following it, moving each block to its designated member costs at
most \eqref{eq:budget} on each internal star edge in either direction.
Write \(\widehat x\) for the entire original state with its blocks
held at these sites. The ideal output of the forward operations is
\[
 \widehat x^{\otimes N}\otimes
 \bigotimes_{\substack{A\in\mathcal P_j\\ |A|\ge2}}
             \phi_A^{\otimes N},
\]
where \(\phi_A\) is a leading eigenvector of \(x_A\), distributed
over \(A\). In particular \(\widehat x\) retains all correlations
between blocks.

Encode each factor by induction. Starting with the ideal product of
the resulting resources and the return pairs, decode each factor and
trim to a common count \(N'\), the minimum of \(N\) and the recovered
counts. Then \(\liminf N'/N\ge1-\delta\). Use the return pairs for
the inverse block operations on these \(N'\) copies. Since
\(N'\le N\) and \(N'\to\infty\), the same allowances suffice and
\[
 \liminf_{n\to\infty}\frac{N'}n\ge(1-\delta)^2\ge1-\varepsilon .
\]

\smallskip
\noindent\textit{The remaining scales.}
Now every \(r_j>\varepsilon/(32LkC_{\rm ext})\), with no restriction
needed when \(\ell=1\). Choose a product vector maximizing squared
overlap with \(x\) and use it as the all-zero word. After adjusting
phase, write
\[
 x=\sqrt{1-p}\,|0\rangle+w,\qquad w\perp |0\rangle,\qquad
 \|w\|^2=p,\qquad 0<p\le1-1/D .
\]
The upper bound follows by testing a product basis. With all but one
factor fixed at the maximizing choice, the contraction of \(x\) on
these factors is nonzero and parallel to the remaining factor.
Thus \(w\) has no word with just one nonzero letter
\cite[proofs of Theorems~1 and~2]{CHS}.

For each cut let \(q_A=1-\lambda_{\max}(x_A)\). The maximal squared
overlap with a product across this cut is \(1-q_A\), so \(q_A\le p\).
Separate one largest eigenvalue from the rest. The remaining mass
\(q_A\) occupies at most \(D-1\) entries, so
\[
 h_2(q_A)\le S_A\le h_2(q_A)+q_A\log_2(D-1).
\]
Hence \(S_A\asymp_D f(q_A)\) on \(0\le q_A\le1-1/D\), with
\(f(0)=0\). The projectors onto chosen leading one-site eigenvectors
commute, so their product has expectation at least \(1-\sum_i q_i\).
Consequently some \(q_i\ge p/k\). Since \(f\) is increasing on
\([0,1]\) and \(f(p/k)\ge f(p)/k\), Section~\ref{sec:fund} gives
\[
 H_1\asymp_{\mathbf d} f(p),\qquad B_e\ge H_\ell=tH_1\ge c_0 t f(p).
\]
Choose \(c_0>0\) small enough that also \(r_j\ge c_0\varepsilon\).

Let \(C_{\rm sp}\) be the constant in Lemma~\ref{lem:sparse} and
fix \(A_D\ge\max\{\log_2(16e),32LC_{\rm sp}/c_0\}\).
If \(\log_2(e/p)\ge A_D/(\varepsilon t)\), then \(p\le1/16\) and
\[
 C_{\rm sp}p\le (C_{\rm sp}/A_D)\varepsilon t f(p)
             \le \delta B_e/(8L).
\]
Group the words of \(w\) by their occupied supports to obtain
\eqref{eq:sparse}. The lemma and \eqref{eq:budget} now give the
prescribed shared labels and enough pairs to restore \(N\) copies.

Otherwise \eqref{eq:cell-range} holds. For \(1\le j<\ell\) and
\(A\in\mathcal P_j\), \eqref{eq:clusterentropy} gives
\[
 (q_A/p) f(p)\le f(q_A)\lesssim_{\mathbf d} S_A
       \le kH_{j+1}\lesssim_{\mathbf d} t_{j+1} f(p).
\]
The commuting leading projectors on these disjoint blocks yield a
product with squared overlap at least \(1-\sum_A q_A\). After phase
alignment its squared distance from \(x\) is at most \(2\sum_A q_A\).
For \(j=0\) the maximizing product gives squared distance at most
\(2p\). This proves \eqref{eq:cell-near} for a format constant \(C_0\).
Proposition~\ref{prop:cover} therefore applies. The integer corner
counts of Lemma~\ref{lem:corners} and the reserved pairs suffice to
recover \(N\) copies here as well.

All counts depend only on the known input and parameters, with zero
counts allowed for short blocks. On a shortage we use a fixed output
so that each operation is trace preserving. In each arrow of
\eqref{eq:round}, compare successive operations on the ideal inputs,
including untouched registers. Contractivity bounds the whole error
by a finite sum of vanishing errors for fixed \(x,\varepsilon\).
This proves both conversions.
\end{proof}

\section{Concluding remarks}

How much do nearly disconnected sources add to the list size?
For three qubits let \(s(\varepsilon)\) be the least size in
Theorem~\ref{thm:list}. For \(0<\tau<1\) let \(s_\tau(\varepsilon)\)
be the corresponding minimum for sources whose three single-qubit
entropies are all at least \(\tau\).
Every link in the restricted problem has \(B_e\ge\tau\).
A single mesh of width \(c_\tau\sqrt{\varepsilon/\log(e/\varepsilon)}\)
therefore suffices by Lemmas~\ref{lem:corners} and~\ref{lem:orbit-cover}
and the budget \eqref{eq:budget}. Do there exist fixed \(\tau>0\)
and \(C<\infty\) such that \(s(\varepsilon)\le C s_\tau(\varepsilon)\)
for all sufficiently small \(\varepsilon\)? Even identical polynomial
exponents would leave this comparison undecided.

The proof also uses a fixed source in taking the block limit.
Can the list still be chosen before the source if the known state
\(x_n\) varies with \(n\)? More precisely, for a fixed format and
loss, can one achieve \eqref{eq:round} with the same list-size bound
along every sequence satisfying
\[
 n\min_{\varnothing\ne A\subsetneq\{1,\ldots,k\}}
     \bigl(1-\lambda_{\max}((x_n)_A)\bigr)\longrightarrow\infty ?
\]
The additive errors in our communication bounds are sublinear for
a fixed source. This alone does not ensure that they fit the Bell
supply as the weakest cut approaches a product.

\section*{AI statement}
OpenAI's GPT-6.3 Astra and GPT-6, Anthropic's Claude Fable 5.2 and
Claude Opus 5.5, and Google's Gemini Carbon assisted with proof
development, exposition and mathematical review. The author takes
full responsibility for all mathematical results and the contents
of this manuscript.

\end{document}